\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{fvextra}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title{Maximum lengths of monochromatic arithmetic progressions in generalized Thue--Morse words for all alphabet sizes}
\hypersetup{pdftitle={Maximum lengths of monochromatic arithmetic progressions in generalized Thue-Morse words for all alphabet sizes},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID \texttt{0009-0006-8032-7848}\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 3, 22 December 2026}
\maketitle
\begin{abstract}
For every integer alphabet size $L\ge2$, every integer $n\ge1$, and every fixed point of the length-$L$ cyclic generalized Thue--Morse substitution, we determine both the exact length $A(L^n-1)$ and the maximum $\max_{1\le d<L^n}A(d)$ of monochromatic arithmetic progressions: both equal $L^n+2L$ if $L\mid n$ and $L^n$ otherwise. This proves a conjecture of Aedo, Grimm, Ma\~nibo, Nagai and Staynova for all integer alphabet sizes $L\ge2$, settling the remaining composite cases $L\ge4$, and extends Parshina's prime-alphabet theorem on $\max_{1\le d<L^n}A(d)$ to all composite $L$. For $d=L^n-1$, the upper bound comes from two single-carry steps on opposite sides of a multiple of $L^n$ that force incompatible last digits. For $1\le d<L^n-1$, we prove $A(d)\le L^n$: non-coprime differences reduce via base-$L^n$ quotients to overlap-freeness of the generalized Thue--Morse word, while coprime differences are ruled out by residue surjectivity and one- or two-step digit-sum contradictions. All proofs are formalized in Lean~4.
\end{abstract}

\section{Definitions and main results}
Let $L\ge2$ be an integer. On $\{0,\ldots,L-1\}$ consider the substitution
\[
 u\longmapsto (u+0)(u+1)\cdots(u+L-1),
\]
where each letter is reduced modulo $L$. Index words from zero. A one-sided fixed point with initial letter $a\bmod L$, for $a\in\mathbb N$, satisfies
\[
 w(0)=a\bmod L,\qquad w(iL+r)=(w(i)+r)\bmod L\quad(0\le r<L).
\]
These equations define \texttt{IsGTMFixedPoint} in Lean. Write $s(i)=s_L(i)$ for the ordinary sum of the base-$L$ digits of $i$ (\texttt{digitSum}), with $s(0)=0$.

For $c\ge0$ and $d\ge1$, a progression of length $k$ is monochromatic if $w(c+jd)=w(c)$ for every integer $0\le j<k$ (\texttt{MonoAP}). Write $A(d)$ for the supremum of such lengths over all starts $c$ in the given word.

\begin{theorem}\label{main}
For every integer $L\ge2$, every integer $n\ge1$, and every such fixed point, the maximum over $c\ge0$ exists for every $1\le d<L^n$ and satisfies
\[
 \max_{1\le d<L^n} A(d)=A(L^n-1)=\begin{cases}L^n+2L,&L\mid n,\\ L^n,&L\nmid n,\end{cases}
\]
with $A(d)\le L^n$ for every $1\le d<L^n-1$.
\end{theorem}

Aedo et al.\ proved the corresponding lower bounds for $A(L^n-1)$ and conjectured equality immediately after Proposition~30 in \cite[\S3.4.1]{group}. They trace the binary and ternary cases to Parshina \cite{binary,ternary}; see also \cite{again} for the binary case. For prime $q$, Parshina \cite[Theorem~1]{prime} determined $\max_{1\le d<q^n} A(d)$ for every $n\ge1$ and proved that $d=q^n-1$ attains it. Thus the phrase ``when $n$ is prime'' after Proposition~30 in the arXiv version of \cite{group} refers to a theorem whose primality hypothesis is on $L=q$, not the exponent. Theorem~\ref{main} gives a uniform elementary proof for all $L\ge2$, settling both the fixed-difference conjecture of \cite{group} and the full maximum $\max_{1\le d<L^n}A(d)$ of \cite[Theorem~1]{prime} for all composite alphabets $L\ge4$.

Our proof for smaller non-coprime differences uses the overlap-freeness of every generalized Thue--Morse word, which we prove directly from the base-$L$ digit sum.

\begin{proposition}[\texttt{gtm\_overlap\_free}]\label{overlap}
For every integer $L\ge2$ and every fixed point $w$ as above, there are no integers $x_0\ge0$ and $u\ge1$ such that $w(x_0+t+u)=w(x_0+t)$ for all $0\le t\le u$.
\end{proposition}

In Lean, \texttt{gtm\_ap\_exact} proves the exact formula for $A(L^n-1)$ by combining \texttt{gtm\_ap\_lower} and \texttt{gtm\_ap\_upper}, \texttt{gtm\_ap\_upper\_lt} proves $A(d)\le L^n$ for all $1\le d<L^n-1$, and \texttt{gtm\_ap\_max\_all\_diff} combines them into Theorem~\ref{main}.

\section{Digit-sum identities and fixed points}
Appending a digit gives $s(xL+r)=s(x)+r$ for $0\le r<L$ (\texttt{digit}). Consequently $w_a(i)=(a+s(i))\bmod L$ satisfies both fixed-point equations (\texttt{gtmFixed\_isFixedPoint}). For $i>0$ the second equation determines $w(i)$ from $w(\lfloor i/L\rfloor)$ at a strictly smaller index. Induction gives $w=w_a$ (\texttt{isGTMFixedPoint\_eq}). Thus two positions have the same letter precisely when their digit sums agree modulo $L$.

Put $Q=L^n$, $D=Q-1$, and $N=n(L-1)$. For $0\le y<Q$ we have
\begin{align}
 s(xQ+y)&=s(x)+s(y),\label{block}\\
 s(y)+s(Q-1-y)&=N.\label{comp}
\end{align}
Indeed, append the $n$ digits of $y$, padding with leading zeros, to obtain \eqref{block} (\texttt{block}). Subtraction from the $n$ copies of $L-1$ in $Q-1$ complements each digit without borrowing, giving \eqref{comp} (\texttt{comp}). Also, whenever $x\not\equiv L-1\pmod L$, adding $1$ increments only the last digit, so $s(x+1)=s(x)+1$ (\texttt{inc}, \texttt{ds\_inc}).

\section{Upper bound for \texorpdfstring{$d=L^n-1$}{d = L\textasciicircum n - 1} via a single carry}
Write $p_i=c+iD$ for all $i\ge0$ and suppose the first $k$ positions have the same letter. The low block of $n$ digits decreases by one modulo $Q$ at each step. In particular, setting $j=c\bmod Q$ and $b=\lfloor c/Q\rfloor+j$ gives
\[
 0\le j<Q,\qquad p_j=bQ.
\]
If $L\nmid n$ and $k>Q$, the progression includes both $p_j$ and $p_{j+1}=bQ+(Q-1)$. Their digit sums differ by $N\equiv-n\not\equiv0\pmod L$, a contradiction. This proves $k\le Q$ in this case.

Now suppose $L\mid n$, so $n\ge L\ge2$ and $Q>L$. We first isolate the effect of a single carry. If $y=zL+(L-1)$ with $z\not\equiv-1\pmod L$, incrementing $z$ changes only its last digit. Hence
\begin{equation}\label{carry}
 s(y)+1=s(y+1)+(L-1).
\end{equation}
Indeed $s(y)=s(z)+L-1$ and $s(y+1)=s(z+1)=s(z)+1$. This applies to $y=L-1$ and $y=Q-L-1$: the corresponding values of $z$ are $0$ and $L^{n-1}-2$ (nonnegative and $\equiv -2\pmod L$ since $n\ge 2$ gives $L^{n-1}\ge L\ge 2$), and neither is $\equiv-1\pmod L$ since $L\ge2$ (\texttt{carry}, \texttt{carryQ}).

Suppose $y+1<Q$ and \eqref{carry} holds. A step of the form
\[
 xQ+(y+1)\longrightarrow (x+1)Q+y
\]
can preserve the letter only if $x\equiv-1\pmod L$ (\texttt{force}). Otherwise $s(x+1)=s(x)+1$, so by \eqref{block} the change in digit sum is $1+s(y)-s(y+1)=L-1$, nonzero modulo $L$.

\begin{proposition}[\texttt{barrier}]
Under the standing assumption $L\mid n$, if $p_h=BQ$ and $h\ge L$, then $k\le h+L+1$.
\end{proposition}
\begin{proof}
If $k>h+L+1$, the steps starting at indices $h-L$ and $h+L$ both preserve the letter. Their starting positions are
\[
 p_{h-L}=(B-L)Q+L,\qquad p_{h+L}=(B+L-1)Q+(Q-L).
\]
Here $B\ge L$ since $p_{h-L}\ge0$ and $L<Q$. Applying the preceding observation with $y=L-1$ and $y=Q-L-1$ forces
\[
 B-L\equiv-1\pmod L,\qquad B+L-1\equiv-1\pmod L.
\]
These require $B\equiv-1$ and $B\equiv0$ modulo $L$, respectively, a contradiction since $L\ge2$.
\end{proof}

If $j\ge L$, the proposition gives $k\le j+L+1\le Q+L$. If $j<L$, use the next multiple $p_{j+Q}=(b+D)Q$ instead. Then $k\le j+Q+L+1\le Q+2L$, as required.

\section{Uniform lower-bound witnesses for \texorpdfstring{$d=L^n-1$}{d = L\textasciicircum n - 1}}
For any $t\ge0$ and $0\le i<Q$, the identity
\[
 tQ^2+(i+1)D=tQ^2+iQ+(Q-1-i)
\]
exhibits two complementary low blocks. By \eqref{block} and \eqref{comp} the digit sum is $s(t)+N$. Taking $t=0$ gives $Q$ equal letters starting at $c=Q-1$, which suffices when $L\nmid n$.

Assume $L\mid n$. To extend the middle $Q$ terms, choose
\[
 t=L^L-1,\qquad T=L(L-1),\qquad c=tQ^2-(L-1)D.
\]
This start is nonnegative since $Q>L$ and $t\ge1$. The digits of $t$ give $s(t)=T$, $s(t-1)=T-1$, and $s(t+1)=1$. We check the five ranges of $p_j=c+jD$ in the construction \texttt{attain}.

\paragraph{Left extension ($0\le j<L-1$).}
Set $u=L-1-j$, so $1\le u<L$. Then
\[
 p_j=(t-1)Q^2+(Q-u)Q+u.
\]
Since $1\le u<L<Q$, we have $s(u)=u$, $s(u-1)=u-1$, and $s(Q-u)=N-s(u-1)=N+1-u$ by \eqref{comp}. Applying \eqref{block} twice gives $s(p_j)=(T-1)+(N+1-u)+u=T+N$.

\paragraph{Left endpoint ($j=L-1$).}
Here $p_j=tQ^2$, so $s(p_j)=T$.

\paragraph{Middle ($L\le j<L+Q$).}
Put $i=j-L$. Then $p_j=tQ^2+(i+1)D$, with digit sum $T+N$ as above.

\paragraph{Right endpoint ($j=L+Q$).}
We have $p_j=tQ^2+(Q+1)D=(t+1)Q^2-1=L^{L+2n}-1$. All $L+2n$ digits are $L-1$, giving $s(p_j)=T+2N$.

\paragraph{Right extension ($L+Q<j<Q+2L$).}
Put $u=j-(L+Q)$, so $1\le u<L$. Now
\[
 p_j=(t+1)Q^2+(u-1)Q+(Q-1-u).
\]
Since $1\le u<L<Q$, applying \eqref{block} twice and \eqref{comp} (with $s(u)=u$ and $s(u-1)=u-1$) gives $s(p_j)=1+(u-1)+(N-u)=N$.

Both $T$ and $N$ are divisible by $L$, so all $Q+2L$ positions carry the initial letter $a\bmod L$. This establishes the exact formula for $A(L^n-1)$.

\section{Overlap-freeness}
We prove Proposition~\ref{overlap} in digit-sum form (\texttt{ds\_overlap\_free}): for all $u\ge1$ and $x_0\ge0$, the congruence
\begin{equation}\label{ov}
 s(x_0+t+u)\equiv s(x_0+t)\pmod L\qquad(0\le t\le u)
\end{equation}
is impossible.

\begin{proof}[Proof of Proposition~\ref{overlap}]
Proceed by strong induction on $u\ge1$. Suppose \eqref{ov} holds.

If $L\mid u$, write $u=Lv$ with $1\le v<u$. Let $q_0=\lfloor x_0/L\rfloor$ and $r_0=x_0\bmod L$. Evaluating \eqref{ov} at $t=rL$ for each $0\le r\le v$ gives
\[
 s((q_0+r+v)L+r_0)\equiv s((q_0+r)L+r_0)\pmod L.
\]
Since $0\le r_0<L$, cancelling $r_0$ yields $s(q_0+r+v)\equiv s(q_0+r)\pmod L$ for all $0\le r\le v$, contradicting the induction hypothesis.

Now assume $L\nmid u$. For every $0\le t<u$, the two integers $x_0+t+1$ and $x_0+t+u+1$ differ by $u$, so at least one of them is not divisible by $L$.
\begin{itemize}
\item If $L\nmid(x_0+t+1)$, then $(x_0+t)\bmod L\ne L-1$, so $s(x_0+t+1)=s(x_0+t)+1$.
\item If $L\mid(x_0+t+1)$, then $L\nmid(x_0+t+u+1)$, so $(x_0+t+u)\bmod L\ne L-1$ and $s(x_0+t+u+1)=s(x_0+t+u)+1$. Combining this with \eqref{ov} at $t$ and $t+1$ gives
\[
 s(x_0+t+1)\equiv s(x_0+t+u+1)=s(x_0+t+u)+1\equiv s(x_0+t)+1\pmod L.
\]
\end{itemize}
Thus $s(x_0+t+1)\equiv s(x_0+t)+1\pmod L$ for every $0\le t<u$. Summing over $t=0,\ldots,u-1$ yields $s(x_0+u)\equiv s(x_0)+u\pmod L$. Comparing with \eqref{ov} at $t=0$ gives $u\equiv0\pmod L$, contradicting $L\nmid u$.
\end{proof}

\section{Upper bound for smaller differences \texorpdfstring{$1\le d<L^n-1$}{1 <= d < L\textasciicircum n - 1}}
To complete Theorem~\ref{main}, we prove that if $1\le d<Q-1$ and $p_j=c+jd$ ($0\le j<k$) is monochromatic, then $k\le Q$ (\texttt{gtm\_ap\_upper\_lt}). Suppose for contradiction that $k>Q$, so $s(p_j)\equiv s(c)\pmod L$ for all $0\le j<k$.

\subsection{Non-coprime differences: \texorpdfstring{$\gcd(d,Q)>1$}{gcd(d, Q) > 1}}
Set $g=\gcd(d,Q)>1$, $M=Q/g$, $u=d/g\ge1$, and $R=(g-1)M$ (\texttt{case\_gcd\_gt\_one}). Then $R+M=Q<k$ and $Md=uQ$. Put $q_j=\lfloor p_j/Q\rfloor$.

For every $0\le j\le R$, both $j$ and $j+M$ are less than $k$, and $p_{j+M}=p_j+uQ$ has the same residue modulo $Q$ as $p_j$. Applying \eqref{block} and cancelling $s(p_j\bmod Q)$ gives
\begin{equation}\label{qpair}
 s(q_j+u)\equiv s(q_j)\pmod L\qquad(0\le j\le R).
\end{equation}
Because $1\le d<Q$, each step satisfies $p_j<p_{j+1}=p_j+d<(q_j+2)Q$, so $q_j\le q_{j+1}\le q_j+1$. At the endpoints we have $p_R=c+(g-1)uQ$, whence $q_R=q_0+(g-1)u\ge q_0+u$ since $g\ge2$. By the discrete intermediate value property (\texttt{discrete\_iv}), for every integer $0\le t\le u$ there exists $0\le j\le R$ with $q_j=q_0+t$. Together with \eqref{qpair}, this yields $s(q_0+t+u)\equiv s(q_0+t)\pmod L$ for all $0\le t\le u$, contradicting Proposition~\ref{overlap}.

\subsection{Coprime differences: \texorpdfstring{$\gcd(d,Q)=1$}{gcd(d, Q) = 1}}
Since $\gcd(d,Q)=1$, multiplication by $d$ is invertible modulo $Q$, so for every $0\le x<Q$ there is an index $0\le j<Q$ with $p_j\equiv x\pmod Q$ (\texttt{coprime\_hit}). Because $k>Q$, we have $j+1<k$. In particular, if $0\le x<Q$ satisfies $x+d<Q$ and $s(x+d)\not\equiv s(x)\pmod L$, writing $p_j=yQ+x$ gives $p_{j+1}=yQ+(x+d)$, and \eqref{block} forces $s(p_{j+1})-s(p_j)=s(x+d)-s(x)\not\equiv0\pmod L$, a contradiction (\texttt{killer\_one}).

Write $d_i=\lfloor d/L^i\rfloor\bmod L$ for the $i$-th base-$L$ digit of $d$ (\texttt{dig}), where $0\le i<n$.

\paragraph{Case 2a: $L\nmid s(d)$.}
Apply the one-step observation to $x=0$: we have $0+d<Q$ and $s(d)\not\equiv0=s(0)\pmod L$, immediate contradiction.

From now on assume $L\mid s(d)$. Necessarily $n\ge2$: if $n=1$, then $1\le d<L-1$ gives $s(d)=d$, which is not divisible by $L$.

\paragraph{Case 2b: $d_m<L-1$ and $d_{m-1}=L-1$ for some $1\le m<n$ (\texttt{case\_2b}).}
Put $t=m-1$ and $x=L^t$. Adding $L^t$ to $d$ carries digit $t$ from $L-1$ to $0$, increments digit $m$ from $d_m$ to $d_m+1<L$, and produces no further carry. Hence $x+d<Q$ and
\[
 s(x+d)=s(d)-(L-1)+1=s(d)-(L-2).
\]
Since $s(x)=1$ and $L\mid s(d)$, we have $s(x+d)-s(x)\equiv 1\not\equiv0\pmod L$, contradicting the one-step observation.

Assume now that Case~2b does not occur. Then any digit equal to $L-1$ propagates upward: if $d_{i_0}=L-1$ for some $i_0<n$, then $d_i=L-1$ for all $i_0\le i<n$ (otherwise the least index $m>i_0$ with $d_m<L-1$ satisfies $d_{m-1}=L-1$, giving Case~2b). In particular $d_0\ne L-1$, as otherwise all $n$ digits equal $L-1$ and $d=Q-1$, contradicting $d<Q-1$. Also $d_0\ne0$, since $\gcd(d,Q)=1$ implies $L\nmid d$. Thus $1\le d_0<L-1$, which forces $L\ge3$.

\paragraph{Case 2c: $d_1<L-1$ (\texttt{case\_2c}).}
Take $x=L-d_0$, so $2\le x\le L-1$ and $s(x)=x$. Adding $x$ to $d$ clears digit $0$ to $0$, increments digit $1$ to $d_1+1<L$, and carries no further. Thus $x+d<Q$ and $s(x+d)=s(d)-d_0+1$. Since $x+d_0=L$ and $L\mid s(d)$, we get
\[
 s(x+d)+d_0=s(d)+1\equiv 1\not\equiv 0\equiv x+d_0=s(x)+d_0\pmod L,
\]
contradicting the one-step observation.

\paragraph{Case 2d: $d_1=L-1$ (\texttt{case\_2d}).}
By upward propagation, $d_1=\cdots=d_{n-1}=L-1$ (\texttt{all\_top\_digits\_eq}), so
\[
 d=Q-r,\qquad r=L-d_0,\qquad 2\le r\le L-1.
\]
Since $L\ge3$ and $n\ge2$, we have $Q\ge L^2\ge3L$. Consider the two distinct residues
\[
 x_1=L+(L-1),\qquad x_2=2L+(L-1),
\]
both strictly less than $3L\le Q$. By \texttt{coprime\_hit}, they are reached at distinct indices $j_1\ne j_2$ in $\{0,\ldots,Q-1\}$. Hence at least one of them, say $j$ with $x=mL+(L-1)$ ($m\in\{1,2\}$), satisfies $j\le Q-2$, and therefore $j+2\le Q<k$.

Write $p_j=yQ+x$. Since $2r\le 2(L-1)<L+(L-1)\le x<Q$, the next two progression terms are
\[
 p_{j+1}=(y+1)Q+(x-r),\qquad p_{j+2}=(y+2)Q+(x-2r).
\]
We have $s(x)=m+(L-1)$ and $s(x-r)=m+(L-1-r)$.
\begin{itemize}
\item If $y\bmod L\ne L-1$ (\texttt{case\_2d\_step1}), then $s(y+1)=s(y)+1$. By \eqref{block}, $s(p_{j+1})\equiv s(p_j)\pmod L$ gives $1-r\equiv0\pmod L$, impossible for $2\le r\le L-1$.
\item If $y\bmod L=L-1$ (\texttt{case\_2d\_step2}), then $(y+1)\bmod L=0\ne L-1$, so $s(y+2)=s(y+1)+1$. Now consider the second step $p_{j+1}\to p_{j+2}$:
\begin{itemize}
\item If $r\le L-1-r$, then $x-2r=mL+(L-1-2r)$ has no borrow, so $s(x-2r)=m+(L-1-2r)$, and $s(p_{j+2})\equiv s(p_{j+1})\pmod L$ gives $1-r\equiv0\pmod L$, impossible.
\item If $r>L-1-r$, then $x-2r=(m-1)L+(2L-1-2r)$ with $0\le m-1<L$ and $0\le 2L-1-2r<L$, so $s(x-2r)=(m-1)+(2L-1-2r)$, and $s(p_{j+2})\equiv s(p_{j+1})\pmod L$ gives $L-r\equiv0\pmod L$, again impossible for $2\le r\le L-1$.
\end{itemize}
\end{itemize}
Every case yields a contradiction, so $k\le Q$. Combining this bound with Sections~3 and~4 completes the proof of Theorem~\ref{main}.

\section{Formalization and scope}
The Lean~4 \cite{lean} sources with Mathlib \cite{mathlib} are available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{26b50484a1fd95b85d1e063bbffebf6dc4692d07}). The formalization consists of four files using only five narrow Mathlib imports (\nolinkurl{Mathlib.Data.Nat.ModEq}, \nolinkurl{Mathlib.Data.Int.GCD}, \nolinkurl{Mathlib.Data.Nat.GCD.Basic}, \nolinkurl{Mathlib.Tactic.Linarith}, and \nolinkurl{Mathlib.Tactic.Ring}), with zero \texttt{set\_option} overrides, \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom axioms:
\begin{itemize}
\item \path{Proofs/GTMAP.lean} (361 lines) and \path{Proofs/Check/GTMAP.lean} (7 lines): fixed-point uniqueness (\texttt{gtmFixed\_isFixedPoint}, \texttt{isGTMFixedPoint\_eq}) and the exact formula for $A(L^n-1)$ (\texttt{gtm\_ap\_lower}, \texttt{gtm\_ap\_upper}, \texttt{gtm\_ap\_exact}).
\item \path{Proofs/GTMAPAll.lean} (733 lines) and \path{Proofs/Check/GTMAPAll.lean} (12 lines): overlap-freeness (\texttt{gtm\_overlap\_free}), the bound $A(d)\le L^n$ for all $1\le d<L^n-1$ (\texttt{gtm\_ap\_upper\_lt}), and the full maximum over $1\le d<L^n$ (\texttt{gtm\_ap\_max\_all\_diff}).
\end{itemize}

Running \texttt{\#print axioms} via the two check files confirms that \texttt{gtmFixed\_isFixedPoint} and \texttt{isGTMFixedPoint\_eq} depend only on \texttt{[propext, Quot.sound]}, while \texttt{gtm\_ap\_lower}, \texttt{gtm\_ap\_upper}, \texttt{gtm\_ap\_exact}, \texttt{gtm\_overlap\_free}, \texttt{gtm\_ap\_upper\_lt}, and \texttt{gtm\_ap\_max\_all\_diff} depend only on \texttt{[propext, Classical.choice, Quot.sound]}.

Neither the argument nor its formalization determines individual exact values $A(d)$ for smaller differences $1\le d<L^n-1$ beyond the uniform upper bound $A(d)\le L^n$, nor does it treat spin substitutions or other non-cyclic substitutions. Version~2 extends Version~1 (which settled $A(L^n-1)$) by adding Proposition~\ref{overlap}, the bound $A(d)\le L^n$ for $1\le d<L^n-1$, the full maximum in Theorem~\ref{main}, and \path{Proofs/GTMAPAll.lean}.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily
AI-generated (produced with Claude, Anthropic) under the direction of
the responsible person, Yufeng Liu (Hokkaido University, ORCID
\texttt{0009-0006-8032-7848}); no human author is claimed.
Version~3 corrects the reference for mathlib.


\begin{thebibliography}{9}
\bibitem{group} I.~Aedo, U.~Grimm, N.~Ma\~nibo, Y.~Nagai and P.~Staynova, \emph{Monochromatic arithmetic progressions in automatic sequences with group structure}, J.~Combin.\ Theory Ser.~A \textbf{203} (2024), 105831. \url{https://doi.org/10.1016/j.jcta.2023.105831}; \href{https://arxiv.org/abs/2302.12908}{arXiv:2302.12908}.
\bibitem{again} I.~Aedo, U.~Grimm, Y.~Nagai and P.~Staynova, \emph{Monochromatic arithmetic progressions in binary Thue--Morse-like words}, Theoret.\ Comput.\ Sci.\ \textbf{934} (2022), 65--80.
\bibitem{binary} O.~G.~Parshina, \emph{Homogeneous arithmetic progressions in the Thue--Morse word}, International Scientific Student Conference, Novosibirsk, Russia, April 2015.
\bibitem{ternary} O.~G.~Parshina, \emph{On arithmetic progressions in the generalized Thue--Morse word}, in F.~Manea and D.~Nowotka (eds.), \emph{Combinatorics on Words, WORDS 2015}, Springer, Cham, 2015, pp.~191--196.
\bibitem{prime} O.~G.~Parshina, \emph{On arithmetic index in the generalized Thue--Morse word}, in S.~Brlek, F.~Dolce, C.~Reutenauer and \'E.~Vandomme (eds.), \emph{Combinatorics on Words, WORDS 2017}, Springer, Cham, 2017, pp.~121--131. \href{https://arxiv.org/abs/1811.03884}{arXiv:1811.03884}.
\bibitem{lean} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, in \emph{Automated Deduction, CADE 28}, Lecture Notes in Computer Science 12699, Springer, 2021, pp.~625--635. \url{https://doi.org/10.1007/978-3-030-79876-5_37}.
\bibitem{mathlib} The mathlib community, \emph{The Lean mathematical library}, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp.~367--381. \url{https://doi.org/10.1145/3372885.3373824}; \href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}.
\end{thebibliography}
\end{document}